\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1.09in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,lmodern,microtype,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{RGB}{19,58,78}
\definecolor{teal}{RGB}{0,93,98}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdftitle={Brownian Bridges for Random de Bruijn Cycles and Sharp Discrepancy for the Thorp Shuffle},
 pdfauthor={Christopher D. Long}}
\newtheorem{thm}{Theorem}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\F}{\mathcal F}
\newcommand{\1}{\mathbf 1}

\newcommand{\TV}{\mathrm{TV}}

\allowdisplaybreaks[1]
\begin{document}
\newcommand{\cov}{\operatorname{Cov}}
\newcommand{\Gam}{\Gamma}
\newcommand{\bb}{\mathcal B}
\newcommand{\calR}{\mathcal R}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Brownian Bridges for Random de Bruijn Cycles\\[4pt]
and Sharp Discrepancy for the Thorp Shuffle\par}
\vspace{10pt}
{\large Christopher D. Long\par}
\vspace{4pt}
{\small 26 December 2026}
\end{center}

\begin{abstract}
A uniform binary de Bruijn cycle of length $N=2^d$ contains each
$d$-bit word exactly once. Starting at a uniform position, we prove
that its linearly interpolated signed partial sums divided by $\sqrt N$
converge to a standard Brownian bridge. The maximum absolute substring
imbalance divided by $\sqrt N$ converges to the bridge range, with
mean tending to $\sqrt{\pi/2}$. For one fair Thorp shuffle, both
unconditionally and given a single cycle, we determine the limiting
law and first moment of the maximum discrepancy over orbit prefixes
and lexicographic edge rectangles. Its scale is $\sqrt N$. The worst
deterministic orders have scale $\sqrt{N\log_2 N}$, with a variational
formula for the leading constant. The proof compares short orbit
segments with independent bits, then rearranges marked pieces by
reversible changes of the feedback table.
\end{abstract}



\section{Introduction and results}
A binary de Bruijn cycle of order $d$ is a cyclic word in which each
binary word of length $d$ occurs once, counting occurrences across
the origin. The constraint fixes all short word counts exactly.
How much imbalance can remain in a long substring? Let $N=2^d$.
Choose a cycle uniformly modulo rotation and an independent uniform
position on it. Encode the bits by signs $\xi_i$, taking
$1$ to $+1$ and $0$ to $-1$. Let $S_N$ denote the linear interpolation of
$S_N(j/N)=\sum_{i=1}^j\xi_i$ and let $\Delta_N$ denote the maximum
absolute sum on a circular substring.

\begin{thm}[Uniform de Bruijn cycle]\label{bridge}
For a standard Brownian bridge $B$ on $[0,1]$,
\[
 \frac{S_N}{\sqrt N}\Longrightarrow B\quad\text{in }C[0,1],
 \qquad \frac{\Delta_N}{\sqrt N}\Longrightarrow
 \max_{u}B(u)-\min_{u}B(u),\qquad
 \E\Delta_N\sim\sqrt{\pi N/2}.
\]
\end{thm}
The entire word has signed sum zero, so its range statistic is
unchanged by rotation. The process statement uses the uniform origin.
The range law is the classical Kuiper limit \cite{kuiper,pw}.

\subsection{The shuffle and its two sampling laws}
Cut a deck into equal halves and interleave the corresponding pairs,
using an independent fair coin to order each pair \cite{thorp}.
Number the positions from zero in binary. The old-to-new position
map is a permutation of $V=\{0,1\}^d$ given by
\[
                 T(au)=u(a\oplus F(u)).
\]
Here $a$ is the first bit, $u$ the $(d-1)$-bit context, and the
table entries $F(u)$ are independent fair bits. We sample one
permutation and iterate that same map. Write $\bar x$ for $x$ with
its first bit flipped. The states $x$ and $\bar x$ are conjugate.

Use $b=0$ for the ordinary law and $b=1$ for the law conditional
on $T$ being a single cycle. In the latter case the first bits
around the cycle recover a de Bruijn cycle. Conversely, the successive
$d$-windows in a de Bruijn cycle specify the permutation. At a given
context the two outputs must be distinct, so the table is uniquely
determined. The classical enumeration of Flye Sainte-Marie and
de Bruijn \cite{flye,db} gives $2^{N/2-d}$ such cycles. Thus the
conditional law is uniform and its conditioning event has probability
exactly $1/N$. This small probability makes unquantified typical-case
approximations insufficient.

\subsection{Orbit discrepancy}
Use ranks $0,\ldots,N-1$ divided
by $N$ in two deterministic orders, chosen before sampling. Write
$f_R(x,y)$ for membership of the rank pair in a half-open interval
rectangle $R\subset[0,1)^2$. Set
\[
 D=\max_{R,\ S\subseteq V,\ |TS\setminus S|\le1}
 \left|\sum_{x\in S} f_R(x,Tx)
       -\frac{|S|}N\sum_{x\in V} f_R(x,Tx)\right|.
\]
One may take any whole cycles and one circular interval of a further
cycle. The set and rectangle can depend on the entire realization.
Indeed each nonempty proper run on a cycle contributes one exit.
All maxima can equivalently use endpoints on the rank grid of mesh
$1/N$. The output order may differ from the input order.

For a two-sided stream of independent fair bits let $\mathsf X_i$ be the
$d$-word at $i$ and put $Y_i^R=f_R(\mathsf X_i,\mathsf X_{i+1})$. Write $g=1$ for the
ordinary lexicographic regime on both axes, $g=d$ for the general
regime (which allows any orders). Define
\begin{equation}\label{kernel}
 \Gam_d(R,Q)=\frac1g\sum_{h=-d}^d\cov(Y_0^R,Y_h^Q).
\end{equation}
Index kernels by rectangles with dyadic endpoints. These are positive
semidefinite by taking long-run covariances of sums. In the
lexicographic regime every fixed entry stabilizes, since only finitely
many leading bits are read. Call the resulting kernel $\Gam_{\rm lex}$.

\paragraph{The limiting random variable.}
For a limiting kernel $\Gam$ take a centered continuous-in-time
Gaussian bridge $B_R$ with covariance
$(\min(u,v)-uv)\Gam(R,Q)$ at times $u,v$. Use the same bridge on
all the following consecutive intervals. Under $b=1$ use just $[0,1]$.
Under $b=0$ cut $[0,1]$ independently into intervals of lengths
\[
 P_i=U_i\prod_{j<i}(1-U_j),\qquad U_i\ \text{independent uniform on }(0,1).
\]
Identify the two ends of each interval for purposes of selecting
arcs. Add bridge increments on selected pieces, splitting a wrapping
arc at the cut. Let $Z_b(\Gam)$ be the supremum in absolute value over
dyadic-endpoint rectangles, any collection of whole intervals and
at most one arc on one other interval. Write
$C_b(\Gam)=\E Z_b(\Gam)$. We establish integrability below.
In particular
\[
 Z_1(\Gam)=\sup_R\big(\max_u B_R(u)-\min_u B_R(u)\big).
\]

\begin{thm}\label{main}
For both laws and either regime, along any sequence with entrywise
convergence $\Gam_d\to\Gam$,
\[
 D/\sqrt{Ng}\ \Longrightarrow\ Z_b(\Gam),\qquad
 \E_b D/\sqrt{Ng}\ \longrightarrow\ C_b(\Gam).
\]
In particular the lexicographic leading constant is
$C_b(\Gam_{\rm lex})$ at scale $\sqrt N$.
There are absolute constants $0<C_b^*<\infty$ such that
\[
 \max_{\rm orders}\E_b D=(C_b^*+o(1))\sqrt{N\log_2 N}.
\]
Section~\ref{var} gives a countable variational formula for $C_b^*$
and characterizes all attainable kernels in the general regime.
\end{thm}
The constants for the full maxima are expectations or suprema of
specified Gaussian functionals. We do not identify a maximizing order
or claim an elementary evaluation. In particular there is no universal
nonzero limit at the larger scale for all orders.

\begin{cor}\label{tests}
Restrict the maximum to the input test of first bit one or to the
input test of strictly more than $d/2$ ones. For the latter put the
inputs in Hamming weight order. Denote these discrepancies by $D_f$
and $D_m$. For $H_b$ the same construction with just one standard
bridge,
\[
 \frac{D_f}{\sqrt N}\Longrightarrow \tfrac12 H_b,\qquad
 \frac{D_m}{\sqrt{Nd}}\Longrightarrow \sqrt{\tfrac12-\tfrac1\pi}\ H_b
\]
with convergence of means. In particular the single-cycle leading
constants are $\sqrt{\pi/8}$ and $\sqrt{\pi/4-1/2}$ respectively.

\end{cor}
In particular $C_b(\Gam_{\rm lex})>0$. The test of the first bit uses ordinary input order. Each test ignores
the output. Under the single-cycle law $2D_f=\Delta_N$ exactly.

\subsection{Prior work and proof strategy}
Gabric and Sawada \cite{gs} study the discrepancy of several explicit
families of de Bruijn sequences. Lipt\'ak and Parmigiani \cite{lp}
study random generation by the Burrows--Wheeler transform and report
numerical estimates of average discrepancy with a nonuniform sampler.
Sawada and Gabri\'c \cite{sg} give algorithms for uniform generation
using arborescences. Theorem~\ref{bridge} concerns the path law and
the expected discrepancy under uniform sampling.

Arratia, Canfield and Hales \cite{ach} proved that the normalized
ranked cycle lengths of the random feedback permutation converge to
the Poisson--Dirichlet law with parameter one. Their proof uses coin
editing and toggling at repeated contexts. Long \cite[Section 12]{long}
also uses switching for the statistics of cycle counts and permutation
order. Lengths alone do not determine the sums of a test along an orbit.
Here the stick lengths arise from a uniform permutation of marked
pieces, with a common Gaussian bridge across the pieces. In particular
the score on each complete circle can fluctuate.

We first bound the effect of reusing a table entry by freezing the
walk on unused states. This gives a simultaneous comparison of short
scores with sliding windows of fair bits. It also gives a contact
count for every two disjoint short strips. That uniformity lets us
reverse a whole sequence of switches even if intermediate tables
leave the single-cycle class. A separate covariance estimate for the
piece scores then yields a finite-population bridge. Dyadic subdivision
controls the supremum over rectangles. Finally a Poisson construction
compares orders across dimensions in the variational problem.

\paragraph{Scales and notation.}
We use absolute constants throughout for sufficiently large $d$.
All estimates for rectangles concern one pair of orders fixed in
advance. Their constants are uniform over the choice of orders.
Set $w=\lfloor d/16\rfloor$, $b_0=2d$, $J=100d$, $B=b_0J$,
$r=\lceil6\log_2 d\rceil$, $h=\lceil A_0d/\log_2 d\rceil$ and
$A_0=10^5$. The lag $B$ is distinguished from the bridge by context.
Let
\[
 t=\lfloor N/d^{80}\rfloor,\quad s=\lceil N^{4/5}\rceil .
\]
The powers leave room for union bounds over all starts and for
conditioning. The constants are asymptotic and can be very large.
Through the local comparison we work under the ordinary law.
\section{Two elementary facts about repeated contexts}
A simple segment is a sequence of distinct states obtained by shifting
and appending bits. In a collection of disjoint simple segments a
contact means two distinct states with the same context. They must
be conjugates. Each position is in at most one contact.

\begin{lem}[Short blocks]\label{pair}
Between two blocks of at most $w$ consecutive positions each, there
are at most three matched pairs of conjugate states if no position on
either side is used twice. This applies to two different strings or
overlapping parts of one string.
\end{lem}
\begin{proof}
Use local coordinates starting at zero in strings $X,Y$. A match
$(i,j)$ has unequal first bits and
$X[i+1,i+d)=Y[j+1,j+d)$. The shift $s=j-i$ cannot occur twice,
since the later first bits would agree. The common core $X[w,d)$
occurs in $Y$ at starts $w+s$. If there are at least two shifts, any
positive difference between shifts is a period of the core, at most
$2w$. These copies are consistent with a single periodic continuation.
Indeed, fix any one such period $p$. For every other shift difference
$q>0$, equality at distance $q$ holds on a full $p$ consecutive
positions since $p+q\le4w\le d-w$. Thus translation by $q$ preserves
the doubly infinite $p$-periodic extension too.

Continue the core periodically in both strings with the corresponding
phases. Let $a_X,a_Y$ be the left endpoints of the maximal intervals
of agreement extending left from the core in $X$ and from the union
of its copies in $Y$. For a given match, read left from the aligned
cores. If the first failure of agreement with the periodic extension
occurs before reaching the mismatched pair, it must occur simultaneously
in both strings because the actual bits there are equal. In this case
$s=a_Y-a_X$. Otherwise at least one failure occurs at the mismatched
pair itself, so $i=a_X-1$ or $j=a_Y-1$. Each of the three alternatives
accounts for at most one match.
\end{proof}

\begin{lem}[Short returns]\label{local}
Except on an event of probability $O(N^{-6})$, the following hold.
\begin{enumerate}
\item Every simple orbit segment of at most $B+2$ states has at most
a fixed constant $K$ of contacts.
\item At most $N^{1/10}$ states $x$ have $T^j x\in\{x,\bar x\}$
for some $1\le j\le B+1$.
\end{enumerate}
\end{lem}
\begin{proof}
We give counting details since large exceptional sets would defeat
the delayed comparison. Use $q=100$. Consider at most $q$ disjoint
simple trajectory strings, each of length at most $B+2$. Sum over
their initial states and compare with independent fair words including
independent uniform initial states. For $l$ strings the multiplier
is at most $N^l2^k$ if their queried positions have at most $k$
contacts. A new context prescribes one fair table entry and a second
use saves at most one bit. Inconsistent prescriptions have zero weight.

With failure probability $O(N^{-10})$, every such collection has at
most a constant $K$ contacts. To see this, truncate in string order
upon reaching $K$ contacts, including the new state. In a collection
with $K$ contacts choose a maximal set of incident positions separated
by at least $3d$ in each string. If its size is $m$, all endpoints
are covered by at most $200m$ blocks of length $w$. Lemma~\ref{pair}
gives $K\le 3(200m)^2$ (assign endpoints to disjoint pieces of the
cover, or use the original blocks). Choose $K$ so large that $m\ge
3(q+20)$. Draw an arrow from each chosen position to a different
chosen position if its partner's $d$-window overlaps that other
window. Outdegree is at most one, since the chosen positions are
separated. The undirected graph is three-colourable by successively
removing a vertex of degree at most two in every induced subgraph.
Retain $q+20$ positions of one colour.

For these specified pairs, equality of the suffixes in the independent
words has probability at most $2^{-(d-1)(q+20)}$.
Condition on all bits outside the retained windows. A partner window
can overlap only its own retained window. If the shift within that
string is nonzero, the $d-1$ comparisons are independent constraints
on its free bits. Read from the side nearest the external bits,
copying in the direction opposite the shift. Equivalently they are
disjoint chains with at most one fixed endpoint per chain. A partner
in a different string simply specifies the suffix. There are only
polynomially many choices in $d$ of lengths and marked indices, with
$q,K$ fixed. The comparison factor $N^q2^K$ proves the assertion.

For the second claim use the first positive hit of $x$ or $\bar x$.
The states up to but excluding the hit are distinct. If there are
$H>N^{1/10}$ such roots, at least $(H/2)^q$ ordered choices give
disjoint pre-hit segments. Each earlier choice rules out at most
$2B+3$ starts on its cycle. On the good collection event their
expected count is at most $2^K(2(B+1))^q$. Indeed for given lengths
the comparison above applies to all pre-hit queries. The endpoint
constraint for each independent word costs $2/N$ even for overlapping
windows, by the same chain argument. Markov's inequality finishes.
\end{proof}

\section{A walk on the unused states}
Start at a specified $x_0$ and expose $x_i=T^i x_0$ to its first
return, using a fresh table entry precisely when its context is new.
At an alive time $i$ the exposed inputs are $P=\{x_0,\ldots,x_{i-1}\}$
and the exposed outputs are $P'=\{x_1,\ldots,x_i\}$, both empty at
time zero. Set $U=V\setminus P$. The remaining inputs of each context
and its remaining outputs are equinumerous. From each input in $U$
choose uniformly among these outputs, killing a move to $x_0$ when
$i>0$. This gives a substochastic matrix $Q$ on $U$ with column
sums at most one, since $V\setminus P'$ differs from $U$ by at most
one exchange. A state in $U$ is forced when its conjugate belongs
to $P$. Freeze $Q$ at this history, so that fresh rows are sampled
with replacement in the auxiliary walk.

Call the history regular when it passes both tests below.
\begin{enumerate}
\item each class of states with given first $d-r$ bits contains
at most $\eta 2^r/d$ elements of $P$.
\item every simple shift segment in $U$ of at most $b_0$ states
contains at most $h$ forced states.
\end{enumerate}
Here $\eta>0$ is a sufficiently small fixed number depending only on
$A_0$. Choose it so that $2^{40A_0+1}2\eta<1/20$, allowing for
two exposed paths later. Conjugation permutes the prefix classes.

\begin{lem}[Frozen kernel]\label{frozen}
At a regular history $i\le t$ let $K_0$ be the $b_0$-step matrix of $Q$
retaining only paths whose $b_0$ pre-transition states are distinct.
For uniform measure $\lambda$ on $U$, a constant $\rho<1$ can be
chosen, say $3/4$, so that
\begin{align}
 \sum_y(K_0^j(x,y)-\lambda(y))_+
   &\le \rho^j+O(N^{-0.9}) \qquad (1\le j\le J),\label{tv}\\
 K_0^J(x,y)&\le C/N .\label{point}
\end{align}
\end{lem}
\begin{proof}
Every surviving path with distinct pre-transition states has a run of $r$ consecutive queries
among its first $d$ with at most $H_0=20A_0$ forced queries, by averaging
over disjoint runs. If any forced query follows such a run, the first
one has at most $H_0$ forced queries among its preceding $r$ steps.
From a fixed state, the $2^r$ possible bit continuations have distinct
endpoints sharing their first $d-r$ bits. A continuation with at most
$H_0$ forced steps has probability at most $2^{H_0-r}$. A union bound
over at most $2d$ possible times thus costs at most
$\epsilon=2^{H_0+1}\eta$, taken below $1/20$.
All remaining paths use fair transitions throughout their last $d$
steps, and hence put mass at most $1/N$ at each endpoint. In particular
each row has excess over $\lambda$ at most $\epsilon$. Also
$\max_{x,y}K_0(x,y)\le2^h/N$ by using the last $d$ steps without
the exceptional-path restriction.

Fill each row deficit with $\lambda$, obtaining a stochastic matrix
$P_0$. A row of $K_0$ of mass $m$ has excess over $m\lambda$ at most
$m(1-m)+\epsilon$. To see this, truncate its density relative to $\lambda$ at one
and use $(z-m)_+\le(1-m)z$ for $0\le z\le1$. Thus any two rows of
$P_0$ have total variation distance at most $1/2+2\epsilon<\rho$.
This contracts total variation by $\rho$ by coupling the common
part of two input laws.

The average row deficit is at most
$b_0/|U|+O(b_0^2 2^h/N)$. At most one unit of total mass is lost per step from the initial counting measure, so
column substochasticity bounds the average killing loss by the first term. Up to the first repeated state the likelihood
ratio to fair bits is at most $2^h$ by regularity. Starting uniformly
on $U$ instead of $V$ costs at most two, and any two distinct
positions of a fair word have equal states with probability $1/N$.
Since $\lambda K_0\le\lambda$ entrywise, the average deficit bounds
$\|\lambda P_0-\lambda\|_{\TV}$. Geometric summation proves
\eqref{tv} by $K_0^j\le P_0^j$ and $h=o(d)$. For \eqref{point}
apply \eqref{tv} at $J-1$, then multiply the excess by
$\max K_0\le2^h/N$ and use $\lambda K_0\le\lambda$.
\end{proof}

\begin{lem}[Regularity up to $t$]\label{reg}
With probability $1-O(N^{-6})$, every start has regular histories at
all alive times through $t$. If $M_l$ counts states of period at most
$l$, then for $1\le l\le t$,
\begin{equation}\label{mass}
  \E M_l\le C l+O(N^{1/10}).
\end{equation}
\end{lem}
\begin{proof}
Stop at the first irregular history or closure. Up to this stop,
count only paths satisfying the first short-window bound of
Lemma~\ref{local} within every window observed so far. We bound
probabilities of specified hits together with survival of these tests,
without conditioning the table on successful tests.

For two observation times with gap at least $B$, condition just before
the last $B$ steps. A simple continuation with at most $K$ contacts
has probability at most $2^K$ times its frozen probability. Only a
second query to a context fresh at freezing can change that ratio. The first
occurrence costs one fair bit under both laws. At the second the
actual conditional probability is zero or one while the frozen
probability is one half.
In particular, by \eqref{point} the probability of a specified
endpoint together with the tests is at most $C_1/N$ given the earlier
history. Similarly, for gaps between $w$ and $B$, using only the last
$w$ steps gives at most $2^{K+h-w}\le2^{-w/2}$. Distinct $w$-bit
outputs lead to distinct endpoints and at most $h$ steps are forced
in the frozen graph. The estimates apply also to the first observation
if the gap from time zero suffices. Conditions referring to later
observations are dropped when bounding the last observation, so these
bounds iterate by the tower property.

For the first regularity test, group observation times by residue
modulo $B$, ignoring the first $B$ times. With $k$ prescribed times
in one group, the probability of visits to a given prefix class
together with the tests is at most $(C_1 2^r/N)^k$.
Violation requires some group to have at least
$k=\lfloor\eta2^r/(2dB)\rfloor$ visits, since $B=o(2^r/d)$.
The union bound within a group is at most
\[
 \binom{\lceil t/B\rceil+1}{k}(C_1 2^r/N)^k
 \le (C_2 /(\eta d^{79}))^k .
\]
For large $d$ the base is below $1/2$. Since $k$ grows at least
as a constant times $d^3$, this suffices for all starts, groups and
classes.

For the second test fix a candidate simple shift string of at most $b_0$
states and form the set of their conjugates. If it witnesses failure,
more than $h$ positions of the past path hit this target set.
In $w$ consecutive past positions there are at most $150$ such hits.
Split the candidate into at most $50$ blocks and use
Lemma~\ref{pair}. Thus one may greedily choose
$k=\lfloor h/200\rfloor$ hit times separated by at least $w$.
The first costs at most $t+1$ after summing its possible times.
Of the remaining gaps let $a$ be at least $B$ and $l=k-1-a$ be shorter.
There are at most $2^k$ choices of their pattern. The long gaps
have total at most $t$ and the short ones have at most $B$ options
each. The probability bound for this candidate and start is at most
\[
 (t+1)2^k\sum_{a+l=k-1}
       \frac{(C_1b_0t/N)^a}{a!}\,(Bb_0 2^{-w/2})^l.
\]
If $l\ge(k-1)/2$ this is superexponentially small in $d$.
Otherwise $\log_2(a!)\ge(A_0/400-o(1))d$ and $C_1b_0t/N=O(1)$.
There are at most $b_0 2^{3d}$ candidates and $N$ roots, so the
total probability is $O(N^{-8})$. At the first failure all positions
of the past being counted are strictly before that failure.
Adding Lemma~\ref{local} proves regularity.

For \eqref{mass}, periods through $B+1$ are covered by
Lemma~\ref{local}. For each later period $j\le t$ use the endpoint
bound at $j-1$ for either of the two possible predecessors of $x_0$.
Sum over roots and periods on the successful event. The failed event
costs at most $N$ times its probability.
\end{proof}

\section{Uniform comparison with a raw bit string}
For each start take a separate supply of fresh fair bits. On a new
query prescribe the table bit to give the supplied output, and ignore
the supplied bit on a repeat or after closure. For a simultaneous
coupling, sample the common table first. For each start use the
actual output on first queries and independent auxiliary bits on all
others. By deferred decisions each individual stream is independent
fair bits, with no independence required between streams.
When the root is uniform and independent it is also independent of
its stream. All auxiliary bits are taken independently of the marks
and randomization in later sections.

Fix a root, write $p$ for its period, and use the history $\F_i$ after
$i$ steps including the supplied bits so far. For $f=f_R$ put
$\mu=\E f(X,Y)$ for the two successive states of a fair $(d+1)$-word.
Define
\[
 X_i=\1_{\{i<p\}}(f(x_i,x_{i+1})-\mu),\quad S_m=\sum_{i<m}X_i,
 \qquad G_i=\E\left[\sum_{x\in V}(f(x,Tx)-\mu)\mid\F_i\right].
\]
Let $W_i$ be the same centered test on the raw $(d+1)$-window at
$i$ in the string formed by the starting word followed by the supplied
bits. Write $W_i^*=\1_{\{i<p\}}W_i$. Include the closing transition
in the actual scores. For $k<p$ put $r_k=(G_k-S_k)/(N-k)$ and
otherwise $r_k=0$. This is the conditional mean centered score of
a uniform remaining input, allowing the closing output.

For $B\le i<t$, set $k=i-B$. Let $E_i$ be the event $k<p$ and
either $p\le i$ or some context repeats among queries $k,\ldots,i$
before closure. Put $e_i=\Prob(E_i\mid\F_k)$. At a regular history
or after closure we have
\begin{align}
 |\E[X_i\mid\F_k]-r_k|&\le C(N^{-0.9}+e_i),&
 |\E[W_i^*\mid\F_k]|&\le e_i.\label{delay}
\end{align}
Indeed for a live history the sublaw of $x_i$ on the good paths
is dominated entrywise by the row of $K_0^J$ from $x_k$. No context
is queried twice within this window, so each factor agrees exactly
with the frozen probability. Goodness is decided before the output
at $i$, which therefore has its frozen output law, with closing
allowed. The sublaw has mass $1-e_i$. Its positive excess over
$\lambda$ is bounded by \eqref{tv}, and the negative excess is larger
by $e_i$. Adding the bad paths costs at most another $e_i$. The raw
window uses only new supplied bits after $k$. Stopping it early
costs at most the probability of closure in the window.

Let $J_i$ indicate a live query that reuses any previously queried
context. On good paths a reuse at $i$ requires $\bar x_i$ to belong
to the $k$ previously exposed inputs at freezing. Thus
\begin{equation}\label{reuse}
  \E[J_i\mid\F_k]\le C(t/N+N^{-0.9}+e_i).
\end{equation}
The estimates concern ordinary conditioning on the past, with no
future regularity restriction.
\subsection*{Two concentration tools}
We include details of the maximal inequalities used below.
If $0\le V_i\le1$ is $\F_{i+1}$-measurable, then for fixed
$0\le k\le B$, on a deterministic range of indices $i\ge B$,
\begin{equation}\label{pred}
 \sum_i\E[V_i\mid\F_{i-k}]\le2\sum_i V_i+C(k+1)u
\end{equation}
except with probability at most $(k+1)e^{-u}$.
Split into classes modulo $k+1$. In each class the products of
$\exp((1-e^{-1})\E[V_i\mid\F_{i-k}]-V_i)$ are supermartingales
by the chord bound for $e^{-v}$ on $[0,1]$. Markov's inequality
and summation give \eqref{pred}.

Suppose a sequence $\Delta_i$ bounded in absolute value by four
forms martingale differences separately in each residue class modulo
$L$. For $v>0,u\ge1$,
\begin{equation}\label{martmax}
 \Prob\left\{\max_m\left|\sum_{i\le m}\Delta_i\right|
 > C(\sqrt{Lvu}+Lu),\ \sum_i\Delta_i^2\le v\right\}\le4e^{-u}.
\end{equation}
For $0<\theta\le1/8$, in each class the exponential of
$\theta\sum\Delta_i-\theta^2\sum\Delta_i^2$ is a supermartingale
since $e^{x-x^2}\le1+x$ for $|x|\le1/2$. Its maximal log $W$,
including zero, has $\E e^{W/2}\le2$. By convexity this also holds
for the average of the $L$ maxima, without independence. Thus the
sum of all maxima is at most $2Lu$ except with probability $2e^{-u}$.
Apply both signs and optimize $\theta$. This use of the average
avoids a logarithmic loss in the number of residue classes.

\begin{lem}[Short scores and coupling]\label{couple}
On an event $\Omega$ of probability $1-O(N^{-5})$, simultaneously
for all starts, all rectangles and $1\le m\le t$,
\begin{align}
 |S_m|&\le C d^{3/2}\sqrt m + N^{0.26},\label{rough}\\
 \left|S_m-\sum_{i<m}W_i^*\right|&\le C\sqrt N/d^{78}.\label{compare}
\end{align}
Also, for all rectangles, the total fair-centered population score
is at most $C\sqrt{Nd}$ in absolute value. At most $C(s^2/N+N^{0.2})$
queries are reuses in any first $s$ steps up to closure.
\end{lem}
\begin{proof}
Use the regularity and short-window events above. The number of
$E_i$ occurring on one trajectory is at most
$(B+1)(1+N^{1/10})$. Charge to closure or the earlier member of a
conjugate pair at distance at most $B$. Apply \eqref{pred} to their
indicators with delay $B$ and $u=40d$. This gives
$\sum_{B\le i<t}e_i\le N^{0.15}$. We also use the reverse inequality
$\sum V_i\le 2\sum\E[V_i\mid\F_{i-B}]+C(B+1)u$ with the same
exceptional probability, from the chord bound on $e^v$ and
$e-1<2$. Equation~\eqref{reuse} then gives
\[
            \sum_{i<t}J_i\le C(t^2/N+N^{0.2}).
\]
The first $B$ terms are absorbed in the remainder. The same
argument on $i<s$ gives $\sum_{i<s}J_i\le C(s^2/N+N^{0.2})$,
since the $t/N$ in \eqref{reuse} can there be replaced by $s/N$.
Include both conclusions in $\Omega$. Since $G_0=0$
and revealing one table entry affects at most two scores,
$\max_{i\le t}|G_i|\le C\sqrt{Nd}$ by the bounded martingale
increment inequality. The same bound holds for the population sum
by independence of the entries. Choose constants for the union
over roots and at most $O(N^4)$ tests.

For $B\le i<m$, the variables $X_i-\E[X_i\mid\F_{i-B}]$ are
martingale differences separately modulo $B+1$. Apply \eqref{martmax}
with $v=4m$, $u=40d$, $L=B+1$. By \eqref{delay} the drift costs
at most
\[
  C N^{0.2}+\frac m{N-m}
          (C\sqrt{Nd}+\max_{a\le m}|S_a|).
\]
Add the initial $B$ terms, take the maximum over prefixes and absorb
the last maximum. This gives \eqref{rough}, including the trivial
case $m\le B$.

For $D_i=X_i-W_i^*$, each reused query changes at most $d+1$ windows
of the raw word, including the edge window of that step. Both scores
stop at the same time. Hence $\sum_{i<t}|D_i|\le
(d+1)\sum_{i<t}J_i$. Apply \eqref{pred} to $|D_i|$ to see that
\[
 \sum_{B\le i<t}(D_i-\E[D_i\mid\F_{i-B}])^2
    \le C(dt^2/N+N^{0.25})
\]
by boundedness and conditional Jensen. With this budget, \eqref{martmax}
at $u=40d$ costs $O(d^2 t/\sqrt N+N^{0.2})$. By \eqref{delay} and
\eqref{rough} the drift costs at most
$C(N^{0.2}+t\sqrt{Nd}/N)$.
Since $t\le N/d^{80}$, this proves \eqref{compare}. We intersect
unconditional concentration conclusions with the required budgets
in this order. There are at most $N^7$ times a polynomial in $d$
events in the union, so the claimed probability follows.
\end{proof}

\paragraph{Short cycles and conditioning.}
For use under either law, apply the probability ratio $N$ only
after the simultaneous estimates have been established under the
fair law. We make no independence assumption on the supplied bits
after conditioning. By \eqref{mass},
$\E_0 M_a\le Ca+O(N^{0.1})$ through $t$. Under $b=1$ these masses
are zero. In either law, let $W$ sum over cycles of length at most
$t$ their largest absolute fair-centered score over all rectangles
and circular intervals. Then
\begin{equation}\label{short}
 \E_b W=o(\sqrt N).
\end{equation}
Below $N^{0.4}$ use expected mass. Above it the expected number per
dyadic length bin is bounded, so \eqref{rough} costs
$O(d^{3/2}\sqrt t+dN^{0.26})$ in total expectation on the good event.
All longer cycles together on that event cost at most $Cd^{42}\sqrt N$
even with one separate interval and test on each, by cutting into
blocks of length at most $t$. The bounds on exceptional events for
the conditional law follow by multiplication by $N$. We never use
the raw bits as iid after conditioning.

\section{Simultaneous contacts and rearrangement}
Write $\bar x$ for the word with first bit flipped and $\bar I$ for
the corresponding image of a set. A strip is a simple consecutive
list of states.

\begin{lem}\label{contacts}
Outside an event of fair probability $O(N^{-5})$, for every two
disjoint strips $I,J$ with respective lengths $u,v\le s$,
\[
 \left||\bar I\cap J|-uv/N\right|\le N^{0.46}.
\]
\end{lem}
\begin{proof}
Fix both roots and lengths. Reveal the first strip through its last
state, querying only its first $u-1$ inputs. Stop on a repeat.
For a simple strip let $A=\bar I$ and explore the second root until
its first repeat or hit of $I$, freezing the process thereafter.
If the root is already in $I$ there is nothing to show. Write $Z_j$
for the live indicator of membership in $A$ at position $j$ of
the second strip (zero after stopping). A hit state causing the
stop is excluded. Let $\F_a$ contain the first exposure and the first
$a$ transitions of the second exploration.

We detail why the lag estimate \eqref{delay} applies with two
paths. Use $B=200d^2$ and a live history at $a=j-B$. Let $P$ be
the queried inputs on both paths and $U=V\setminus P$. Freeze each
remaining row at the uniform distribution on unused outputs of that
context. Kill transitions to either initial root or the last state
of $I$. This removes all possible collisions with either list.
Indeed the other old states were already outputs, and the last
state of $I$ is also an old output unless $u=1$. The kernel on $U$
is column substochastic, with total deficit at most three.

Regularity holds separately for each exposed prefix on the event of
Lemma~\ref{reg}. Thus the deleted counts in each prefix class
and the forced counts along every simple candidate in $U$ obey the
sum of the two bounds. Our choice of $\eta$ permits this doubling. The proof of Lemma~\ref{frozen}
now uses $2h$ forced states and $40A_0$ in the short run, with the
average killing term at most $3(2d)/|U|$. The same positive excess
bound $O(N^{-0.9})$ holds after $B$ steps for the kernel retaining
distinct pre-transition inputs within each $2d$-step block.

Let $e_j$ be the conditional probability at $a$ of stopping by $j$
or repeating a context in the live window from $a$ through $j$,
set to zero if already stopped. Before either event, a path agrees
with its frozen likelihood. The live good endpoint sublaw has mass
$1-e_j$ and is dominated by the preceding kernel. Its negative
deficit relative to uniform on $U$ exceeds its positive excess by
$e_j$. Consequently at regular live histories
\[
 \left|\E[Z_j\mid\F_a]-\frac{|A\setminus P|}{N-|P|}\right|
       \le C(N^{-0.9}+e_j).
\]
On the short-return event of Lemma~\ref{local}, at most
$(B+1)(1+N^{0.1})$ of the corresponding bad windows actually occur,
by charging to the stop or the earlier conjugate. Applying the
predictable-sum inequality \eqref{pred} gives
$\sum e_j\le N^{0.15}$ except on a further negligible event.
For the sum of $Z_j-\E[Z_j\mid\F_{j-B}]$ over $B\le j<v$, split
modulo $B+1$ and use bounded differences in each class. This costs
$O(d^{3/2}\sqrt s+d^3)$ by Cauchy--Schwarz. Take tail parameter
$100d$ in both arguments and union over at most $N^4$ specifications.
These are unconditional estimates for stopped explorations.

On disjoint simple strips all the relevant histories are live. Put
$H=|\bar I\cap J|$. Bounding the conditional means above by
$u/(N-2s)$ plus the errors first gives $H=O(N^{0.6})$.
The loss $|A\cap P|$ is at most $H$ plus twice the internal reuse
count of the first strip including its last state. This too is
$O(N^{0.6})$ by Lemma~\ref{couple}. Replacing the fractions by
$u/N$ therefore costs $O(sN^{0.6}/N+s^3/N^2)=O(N^{0.4})$ in total.
The initial $B$ observations and the concentration errors fit in
$N^{0.46}$. This proves the claim.
\end{proof}

\paragraph{The marked partition.}
Set $k=\lceil d^{120}\rceil$, $m=N/k$ and $L_0=\lceil md^2\rceil$.
Thus $s\ll m\ll L_0\ll t$ with $ks=o(m)$. Choose $k$ distinct uniform labelled marks independently of the
table. A piece starts at a mark and ends immediately before the next
mark. Label it by its terminal mark. The permutation $\beta$ of next
marks also gives the next-piece order in these labels. Independently
sample a target $\pi$ uniformly from all label permutations if $b=0$
and uniformly from all $k$-cycles if $b=1$.

\begin{lem}\label{switch}
There is a coupling to a final table of the same law, with the same
marks, such that except with probability $O(N^{-0.09})$ its marked
order is $\pi$, all unmarked cycles are unchanged and of length at
most $t$, and the following hold for every rectangle. The sum of the
absolute changes of the fair-centered piece totals is at most
$N^{0.45}$. Every interval of a final piece has fair-centered score
$o(\sqrt N)$ with a deterministic uniform bound.
\end{lem}
\begin{proof}
For each ordered pair $(\beta,\pi)$ choose a shortest list of right
transpositions sending $\beta$ to $\pi$, of length at most $k$.
Choose for the reverse pair the reversed list, with the empty list
for equality. At each move require the two pieces starting at the
indicated marks to have length at least $s$. Choose a conjugate
pair between their first $s$ states and flip the feedback bit there.
This changes only those two successors, exchanging tails after
prefixes of lengths from one to $s$. The new next-mark map is
right-multiplied by the specified transposition. The move is
reversible with the same indices whenever the new two lengths are
also at least $s$.

Here is a symmetric rule accounting for exceptional inputs.
Let $Y,Y'$ count the possible pairs between the two length-$s$
prefixes before and after a proposed flip, taking count zero when
a required length is too small. Give a reversible proposal mass
$1/\max(s^2/N,Y,Y')$. These masses sum to at most one since
there are at most $Y$ proposals. Abort with the unused probability, returning
the \emph{original} table on any abort. Otherwise run the whole list.
Conditional on fixed marks a completed trajectory has the same
weight as the reversed trajectory, including the probability of
choosing the target. Indeed the new next-mark map is exactly $\pi$,
so the reverse choice of target $\beta$ has probability $1/k!$ or
$1/(k-1)!$ under the respective laws. The two counts at every
reversed step are interchanged. Unmarked cycles stay fixed because both cut
edges lie on pieces, and each new piece connects consecutive marks.
Hence a completed trajectory for $b=1$ returns to the single-cycle
class even though intermediate tables can leave it. Summing over
trajectories and adding the abort diagonal proves symmetry and
preservation of the original uniform law.

With probability $1-O(N^{-0.15})$ all original piece lengths are
between $(2k+4)s$ and $L_0$, and no unmarked cycle exceeds $t$.
For the lower cutoff $a$ use $k\E_b M_a/N+O(k^2a/N)$, by counting
short returns and close pairs of marks. A gap above $L_0$ or a long
unmarked cycle leaves a stretch of $L_0$ distinct states without
marks, of probability at most $N\exp(-kL_0/N)$ by a union bound.
Include the good events in Lemmas~\ref{couple} and~\ref{contacts} for the original table.

Each move alters lengths by at most $s$. Every intermediate prefix
of length $s$ is a union of $O(k)$ original strips, since each flip
cuts just two lists. Thus Lemma~\ref{contacts} on the original table,
summed over pairs of strips, bounds both $Y$ and $Y'$ by
$s^2/N+O(k^2N^{0.46})$ with the matching lower bound. This applies
even to each proposed next state. The lower cutoff on the initial
lengths leaves every current length greater than $s$ after at most
$k$ moves. All proposals are reversible. Writing $\mu_*=s^2/N$ and
$e=Ck^2N^{0.46}$, the probability of a move is at least
$(\mu_*-e)/(\mu_*+e)$ at every stage. Hence the total abort
probability is $O(k^3 N^{-0.14})$.

Each terminal label retains an original suffix with at most $ks$
states deleted and at most $ks$ added at its front, by induction.
Isolate all changed outgoing scores as singletons. After splitting
at retained suffixes, the changed portions and deleted prefixes form
$O(k)$ original intervals of length at most $ks$, plus $O(k)$
singletons. By \eqref{rough} their total absolute cost is at most
$Ck(d^{3/2}\sqrt{ks}+N^{0.26}+1)\le N^{0.45}$. An interval of a
remaining suffix costs at most $Cd^{3/2}\sqrt{L_0}+N^{0.26}$.
\end{proof}

\section{Covariance on marked pieces}
Let $z_i(R)$ be the original fair-centered score for terminal label
$i$ if its original cycle has length greater than $t$, and zero
otherwise. Put $\alpha=1-M_t/N$ and let
\[
 v_i(R)=(z_i(R)-k^{-1}\textstyle\sum_j z_j(R))/\sqrt{Ng}.
\]
Use the same definitions for all rectangles with endpoints on the
rank grid. A coarse rectangle always has the same score as its union
of cells on the finer grid.

\begin{lem}\label{covar}
There is an event depending only on the initial environment and
marks, of probability $1-O(N^{-3})$ under either law, on which
uniformly over rank rectangles,
\begin{align}
 \max_{i,R}|v_i(R)|&\le C d^{5/2}/\sqrt k,\label{inf}\\
 \left|\sum_i v_i(R)v_i(Q)-\alpha\Gam_d(R,Q)\right|
 &\le Cd^{-12}.\label{emp}
\end{align}
\end{lem}
\begin{proof}
Include \eqref{rough}, \eqref{compare} and the upper cutoff $L_0$
for the marked lengths in the event. The latter fails with
probability at most $Ne^{-kL_0/N}$. This proves \eqref{inf} directly.
For \eqref{emp} we prove a simultaneous estimate on chunks of lengths
$t/3\le a\le t$ from any root whose first $a$ states are distinct.
Only for this proof work under the fair law before conditioning.

Condition on the table and consider the pattern of marks on such a
chunk. Its law is that of independent Bernoulli marks of parameter
$k/N$ restricted to the chunk, conditional on having exactly $k$ marks
in the population. This conditioning costs at most $C\sqrt{k}$ by
Stirling's formula. Except with probability $O(N^{-10})$ simultaneously
over roots and lengths, there are at most $3t/m$ marks, and every
stretch of $L_0$ distinct states contains a mark. These claims follow
by the binomial tail and the gap bound. Consecutive marks inside a
chunk determine complete pieces with both endpoints there. Their
lengths sum to $a+O(L_0)$.

The mark positions on any specified simple chunk have the same
conditional distribution given the table and auxiliary bits.
For the concentration argument one may accordingly sample a pattern
independently of a fixed root's raw stream. More precisely, if
$E$ asserts simplicity, $p_\omega$ is the fixed probability of a
particular internal mark pattern $\omega$ on distinct states and
$F_\omega$ is a raw failure event for that pattern, then
\[
 \Prob(E,\text{pattern}=\omega,F_\omega)
 =p_\omega\Prob(E\cap F_\omega)\le p_\omega\Prob(F_\omega).
\]
Sum this inequality over acceptable internal patterns. All further
restrictions on marks outside the chunk can be dropped. For each fixed pattern
as above, discard the first $d$ scores on each complete raw piece
(or the whole piece if shorter). Its remaining windows use only the
appended bits indexed by that piece. Different pieces now use disjoint
independent bits. Denote the trimmed raw sums on a piece of length $l$
by $A_R$. By counting pairs at each lag,
\[
 \E A_R A_Q=l g\Gam_d(R,Q)+O(d^2),
\]
also for $l\le 2d$. Indeed each lag in $[-d,d]$ loses at most $2d$
pairs. Each raw sum is a bounded-difference function of at most $L_0$
bits with per-bit change at most $d+1$. Therefore, except with
probability $O(N^{-30})$ for a specified piece and test, its absolute
value is at most $C d^{5/2}\sqrt m$, choosing $C$ large.

Clip each sum at this last bound in both directions. The change in
the expected product is $O(N^{-28})$ by the trivial size bound.
The clipped products are independent across pieces with absolute
bounds $Cm d^5$. Hoeffding's inequality at threshold $td^{-12}$
gives failure probability at most
\[
 2\exp\{-c(t/m)d^{-34}\}\le 2\exp(-c' d^6).
\]
Remove the clipping by the preceding tail bound. No union over
patterns is required, since the estimates are uniform conditional
on an independently generated pattern. Union over at most $N^2$
chunks, $O(N^8)$ pairs of tests, and polynomially many pieces is
harmless. The deterministic lag errors and the omitted boundary
lengths contribute at most $C(d^2t/m+dL_0)=o(td^{-12})$.

For each piece, \eqref{compare} applied at both endpoints from the
chunk root restores the actual sums at cost at most
$C\sqrt N/d^{78}+d=O(\sqrt m\,d^{-18})$ per sum. On the event just
obtained the product changes total $O(td^{5/2-18})$. It follows that
the sum of actual products inside every such chunk equals
$a g\Gam_d(R,Q)+O(td^{-12})$.

Partition each long cycle into chunks of these lengths, for example
by dividing as evenly as possible into $\lceil p/t\rceil$ parts for
period $p>t$. There are $O(N/t)$ boundaries. At most one extra piece
per boundary needs to be counted, at total cost
$O((N/t)md^5)=o(Nd^{-12})$ by \eqref{rough}. Finally the sum of the
$z_i(R)$ is at most $Cd^{42}\sqrt N$ in absolute value by the long
cycle bound. Subtracting the means thus costs $O(d^{84}/k)$ after
normalization. This proves \eqref{emp}. The fair-law failure bounds
allow multiplication by $N$ for the conditional law.
\end{proof}

\paragraph{Reduction of the discrepancy.}
Set all vectors $v$ to zero if the initial event of Lemma~\ref{covar}
or the initial score and population bounds fail. This truncation is
independent of the target $\pi$. Write
\[
 H_\pi(v)=\max_{|\pi A\setminus A|\le1}\left|\sum_{i\in A}v_i\right|,
 \qquad D'=\max_R H_\pi(v(R)).
\]
For the final table $\widetilde T$ of Lemma~\ref{switch},
\begin{equation}\label{reduce}
 \E_b|D(\widetilde T)/\sqrt{Ng}-D'|=o(1).
\end{equation}
Take success to include the initial events used in the truncation,
in addition to successful rearrangement with the length bounds
of Lemma~\ref{switch}. This changes the failure probability by
$O(N^{-3})$. On success
the unmarked cycles cost at most $W$ for fair centering. For a
selection on the final table there are at most two partial pieces,
each used in at most two intervals. The full pieces have at most
one exit in $\pi$. Conversely each such selection of whole pieces
lifts. All these comparisons are simultaneous over rectangles.

The sum of the absolute original scores of pieces on short marked
cycles is negligible in expectation on the good event. The expected
number of their starting marks is $k\E_b M_t/N=O(k/d^{80})$. Each
piece costs at most $Cd^{5/2}\sqrt m$ by \eqref{rough} and the upper
cutoff. Their product is $o(\sqrt N)$. This controls the error even
if these pieces are rearranged. Combined with \eqref{short} and the
repair bound this also shows that the final fair-centered population
total differs from $\sum_i z_i(R)$ by $o(\sqrt N)$ in expected
supremum on success.

The empirical subtraction uses the selected length fraction, whereas
the vector centering uses $|A|/k$. Let $l_i$ be the original lengths
of \emph{all} marked pieces and $q=\sum l_i$. For any comparison just
made the two fractions differ by at most
\[
 H_\pi\big((l_i-q/k)_{i=1}^k\big)/N
       +2M_t/N+O((ks+L_0)/N).
\]
Indeed unmarked mass is at most $M_t$, each flip changes at most two
lengths by at most $s$, and the remaining error covers partial pieces.
The first term has expectation on the length cutoff at most
$C\sqrt{L_0/N}$, by the uniform ordering estimate below applied before
restricting to success. Multiply by the uniform bound $C\sqrt{Nd}$
for the initial population, adding $W$ for omitted short cycles.
This costs $o(\sqrt N)$ in expectation. In particular no empirical
drift survives for general orders.

On failure $D'\le C\sqrt k\,d^{5/2}$ by truncation. For the final
table use its preserved law, charging its short cycles unconditionally
by \eqref{short}, and its long cycles and global centering by
$Cd^{42}\sqrt N$ times the failure probability. The exceptional
final score event costs $O(N\cdot N^{-4})$. This proves
\eqref{reduce}, also for a restricted test family.

\section{Uniform orders and passage to the limit}
For either target law and $M$ centered real vectors $w$ on $k$
labels we use
\begin{equation}\label{max}
 \left\|\max_w H_\pi(w)\right\|_2
 \le C\sqrt{1+\log M}\max_w\|w\|_2 .
\end{equation}
On the right is the Euclidean norm. To verify the estimate, condition
on cycle sizes $a_i$ and fill the circular slots by a uniform random
order. The expected absolute total on one circle is at most
$\sqrt{a_i/k}\|w\|_2$ by sampling without replacement. Concatenating
the slots, the expected maximal absolute prefix sum is at most
$C\|w\|_2$. Divide the prefix sum at $j$ by $k-j$ to obtain a
martingale, apply Doob's inequality to the first half and reverse
for the rest. An arc costs at most four prefix maxima. Reveal label
slots in decreasing order of $|w_i|$. Changing the next slot swaps
two labels and changes the maximum by at most $2|w_i|$. Bounded
differences and integration of the union bound give the asserted
estimate conditionally with an additional term
$\sum_i\sqrt{a_i/k}$ in the bracket alongside $\sqrt{1+\log M}$.
This sum has bounded second moment. For the uniform permutation use
$\E C_a=1/a$ and $\E C_a(C_c-\1_{\{a=c\}})\le1/(ac)$ for cycle
counts, by counting disjoint cycles. For one circle the sum is one.

The following finite-dimensional argument is a version of the
exchangeable-increment invariance principle. See Kallenberg
\cite[Chapter 3]{kal} for general background. We include a proof
to track the random cuts and first moments.

\begin{lem}\label{clt}
For a fixed finite family of centered vectors with maximum absolute entries
tending to zero and Gram matrices converging to $\Gam$, their maximum
$H_\pi$ converges in law and mean to the corresponding finite-family
$Z_b(\Gam)$.
\end{lem}
\begin{proof}
First concatenate slots in size-biased cycle order, with the lengths
sampled independently of the uniform slot assignment. This gives
the right law by conjugation invariance. Under $b=0$ successive lengths
are uniform from one through the remaining size by the cycle of a
specified unused label. Thus their normalized finite prefixes converge
to the stated stick lengths. Under $b=1$ the length is $k$.

Generate the slot order by independent uniform keys $U_i$. With
column vectors $w_i$ of scores, the process
$\sum_i w_i(\1_{\{U_i\le u\}}-u)$ has the required finite-dimensional
limits by the bounded triangular-array central limit theorem.
For one coordinate on any interval of length $\delta\le1/2$, its
increment process in elapsed time $r$ has the same law as the process
from zero through $\delta$, by translation of keys modulo one.
Dividing by $1-r$ gives a martingale for the arrival filtration.
Expansion of the fourth moment and Doob's inequality bound the
fourth moment of the maximal increment by
\[
 C\left(\delta^2\Big(\sum_i w_i^2\Big)^2+
             \delta\max_i w_i^2\sum_i w_i^2\right)
\]
in that coordinate. Summing over a mesh gives tightness with continuous
limits. The uniform empirical quantiles converge uniformly to the
identity, so evaluating at the ordered keys gives the same bridge
limit for interpolated prefix sums.

For finitely many circles the maximum over selections is continuous
under uniform convergence of paths and convergence of cut locations,
by uniform continuity. On a polygonal path endpoints of optimal arcs
can be taken at mesh points. The remaining circles have vanishing
expected cost uniformly as their starting index tends to infinity.
Indeed on a circle of size $a$ the expected largest absolute arc
is $O(\sqrt{a/k}\|w\|_2)$ by the same prefix martingale through $a$
if $a\le k/2$ and the global estimate otherwise. Conditional on
the remaining size $r$, the expected sum of the square roots of
remaining normalized sizes is at most $2\sqrt{r/k}$. The expected
remaining fraction after $j$ circles is at most $2^{-j}$. The
Brownian estimate follows also from expected oscillation on length
$p$ bounded by $C\sqrt p$ for a standard bridge. Finally
\eqref{max} gives uniform integrability.
\end{proof}

\paragraph{From a finite grid to all rectangles.}
For each fixed dyadic grid $\alpha\to1$ in probability by the mass
bound. Lemma~\ref{covar} and Lemma~\ref{clt} give joint convergence
of the maxima on any fixed collection of grids and convergence of
their means. Indeed one may pass to an almost surely convergent
subsequence of the Gram data from any subsequence and apply the
deterministic lemma conditionally, using \eqref{max} and the
deterministic Gram bounds for integrability.

For an aligned dyadic cell with coordinate levels $l_1,l_2$ put
$L=l_1+l_2$. Its probability is at most $2^{-L/2}$ by the marginals.
In the general regime only $2d+1$ lags occur. In lexicographic order
the test reads at most $1+L$ bits for $l_1,l_2\le d$. Thus
\begin{equation}\label{tail}
 \Gam_d(R,R)\le C(1+L)2^{-L/2}.
\end{equation}
Combine \eqref{emp} and \eqref{max} for the $2^L$ cells of this level
pair. The expected maximum is at most
$C((1+L)2^{-L/4}+\sqrt{1+L}\,d^{-6})$.
Truncate each axis interval to the union of its contained mesh cells
of level $r$. The full dyadic decomposition into maximal aligned
subintervals has at most two terms per level per axis. The discarded
products have $L>r$, with at most four products per level pair.
The common truncation of the vectors preserves additivity.
Consequently the expected error in $D'$ is bounded by
\[
 C\sum_{L>r}(1+L)^2 2^{-L/4}+O(d^{-7/2}).
\]
Passing first to finite grids then using monotone convergence proves
integrability of the countable limiting supremum and the same
vanishing tail estimate there. Increments on whole circles are
absolutely summable for each test by the square-root length estimate.
The grid approximation and \eqref{reduce} prove the first assertion
of Theorem~\ref{main}. The same argument shows continuity of
$C_b(\Gam)$ and of the limiting law in the entrywise topology on
attainable kernels. For finite grids use continuity of a matrix square
root applied to independent bridges and the integrable sum of circle
oscillations.

\begin{proof}[Proof of Corollary~\ref{tests}]
First bits have variance $1/4$ and zero covariance off the diagonal.
For strict majority at lag $\lfloor du\rfloor$ with $0<u<1$,
split the two sums into their shared and disjoint portions. Their
normalized sign sums converge to standard normals of correlation
$1-u$. The probability of a tie tends to zero. By rotational symmetry
of two independent normals the limiting indicator covariance is
$\arcsin(1-u)/(2\pi)$. Dominated convergence of the lag step functions
gives variance parameter
\[
 \frac1\pi\int_0^1\arcsin(1-u)\,du=\frac12-\frac1\pi.
\]
The majority threshold is a moving interval, so apply the finite-vector
argument directly to this one coordinate. For a standard bridge the
range has the Kuiper law \cite{kuiper,pw}. Its expected value is
$2\int_0^\infty e^{-2x^2}dx=\sqrt{\pi/2}$ by reflection for the
one-sided maximum and symmetry. This gives the stated constants.

\end{proof}

\begin{proof}[Proof of Theorem~\ref{bridge}]
Start the final cycle at the mark with label
one. The trajectory symmetry in Lemma~\ref{switch} holds conditional
on the marks, so this gives a uniform origin independent of the final
table. In the ideal order the successive terminal labels are
$\pi(1),\ldots,\pi^k(1)=1$. This is a uniform ordering conditioned to
end in label one. Moving label one to the end of an unrestricted
uniform ordering changes every partial sum by at most twice the
largest absolute entry. Thus the proof of Lemma~\ref{clt} applies to
the first-bit path, and multiplying by two gives a standard bridge.
There are no omitted cycles or total first-bit drift. The partial
sums at piece boundaries differ from their ideal values by $o(1)$
after scaling, simultaneously by Lemma~\ref{switch}. The physical
boundary times differ uniformly from $j/k$ by at most
$H_\pi((l_i-N/k)_i)/N+O(ks/N)=o_{\Prob}(1)$ by \eqref{max}.
Within pieces the oscillation tends to zero by Lemma~\ref{switch}.
Tightness of the ideal paths now gives the asserted path convergence.
Finally the signed total vanishes, so the maximal absolute substring
sum is the range, unchanged by permitting wraparound. It equals
$2D_f$ exactly. Its mean convergence follows from the discrepancy
argument above.
\end{proof}

\paragraph{Fair centering and the inverse.}
The same limits hold for a fair table when the empirical proportion
is replaced by the probability of a uniform $(d+1)$-bit word.
For ordinary lexicographic order the full-population correction is
at most two deterministically, also on a single cycle. Indeed an
output interval splits at most two sibling pairs, and only split
pairs contribute. In general orders under the ordinary law the
expected supremum of the population error is $O(\sqrt N)$.
For a dyadic cell of level sum $L$ the uncentered contributions of
different contexts are independent, between zero and two, with
sum of variances at most $2N2^{-L/2}$. Bernstein's inequality and
a union bound over the $2^L$ cells give expected maximum absolute
centered error $O(\sqrt{N(1+L)}\,2^{-L/4}+1+L)$. Summation over
level pairs as above proves the bound, negligible at scale
$\sqrt{Nd}$. Under single-cycle conditioning a direct union bound
over rank rectangles at threshold $C\sqrt{Nd}$ under the fair law
still suffices for the sharp general \emph{order} with fair centering,
using the same input witness. Our general conditional limit theorem
uses empirical centering. For the inverse permutation the empirical
claims follow by transposing rectangles and mapping the selected
sources to their images.

\section{The extremal constant}\label{var}
We give a formula using only a countable family of fixed stationary
models. This step ensures that optimizing separately at every dimension
gives a genuine limit. Throughout this section $g=d$.

For each $n\ge1$ take any two orders on $n$-bit words. On the real
line use independent layers of stationary Poisson points, each of
rate $\lambda=n+1+n^{3/4}$. Each point carries an independent fair
bit and two independent uniform $[0,1)$ variables. At location $x$,
use the first layer with at least $n+1$ points in $[x,x+1)$, almost
surely present for each fixed $x$. Read the bits of the first $n+1$
points. Rank the first $n$ and last $n$ bits in the respective orders.
Add the two uniform variables of the first point to the respective
integer ranks and divide by $2^n$. Denote this pair by $A_x$.
It has uniform marginals. Let
\[
 K(R,Q)=\int_{-1}^1
   \cov(\1_R(A_0),\1_Q(A_u))\,du.
\]
Write $\mathcal K$ for the countable family of these kernels. Only
disjoint unit windows are needed for independence at distances at
least one. Measurability follows by using successively more layers.

\begin{prop}\label{varprop}
The attainable entrywise limits of \eqref{kernel} in the general
regime are exactly $\overline{\mathcal K}$. Every member of the
closure is attainable along all dimensions tending to infinity.
In particular
\begin{equation}\label{constant}
 C_b^*=\sup_{K\in\mathcal K} C_b(K)=
            \max_{K\in\overline{\mathcal K}} C_b(K).
\end{equation}
\end{prop}

\begin{proof}
First approximate an arbitrary pair of orders at dimension $n$ by
its Poisson model. For any fixed grid and large $n$ the uniform
variables do not affect membership. In computing the integral replace
the layer rule at both locations by reading the next $n+1$ points
of layer one without a distance cutoff. The error is
$O(\Prob\{\operatorname{Pois}(\lambda)\le n\})=o(1)$ uniformly in the
orders by the lower tail bound. For $u\ge0$, conditioning on the
number of points in $[0,u)$ gives the covariance
\[
 \sum_{j=0}^n c_j \exp(-\lambda u)(\lambda u)^j/j!,
 \qquad c_j=\cov(Y_0^R,Y_j^Q)
\]
for the raw $n$-word tests. Negative lags exchange the tests.
The integral of each weight on $[0,\infty)$ is $1/\lambda$.
The sum of the omitted integrals beyond one is at most
$(n+1)\Prob\{\operatorname{Pois}(\lambda)\le n\}/\lambda$
by integration by parts. Thus
\[
 K(R,Q)=\frac{n}{\lambda}\Gam_n(R,Q)+\frac{c_0}{\lambda}+o(1).
\]
The extra zero lag comes from the two half-lines. This proves one
inclusion since $\Gam_n$ is uniformly bounded.

For the converse fix the Poisson model and a dyadic grid. We show how
to simulate it at every sufficiently large binary dimension $D$.
First keep only $H$ layers, using fixed default outputs if no layer
qualifies, and discretize the two auxiliary marks to sufficiently
many leading bits for the grid. The probability of resorting to
default at a given location is
$\epsilon_H=\Prob\{\operatorname{Pois}(\lambda)\le n\}^H$.
For fixed $H$ this requires a finite set of point types including the
layer, bit and discretized marks. Let their intensities be $\lambda_j$,
summing to $H\lambda$.

In a two-sided iid binary string, declare a candidate at each occurrence
of a one followed by $a$ zeros, choosing $a$ with
$H\lambda/D\le 2^{-a-1}<2H\lambda/D$. Use the next
$r=\lceil 2\log_2 D\rceil$ bits to allocate disjoint ranges to the
types with probabilities $\lambda_j/(D2^{-a-1})$ rounded down to
multiples of $2^{-r}$, discarding the leftover. Rescale locations
by $1/D$. These typed points converge on bounded intervals to the
independent Poisson processes of the specified rates. Here is a
direct verification. In any fixed joint factorial moment of order
$p$, tuples of distinct starts at mutual distance greater than
$a+r$ have independent decisions with probabilities
$\lambda_j/D+o(1/D)$. Closer tuples number $O_p(D^{p-1}\log D)$.
If two candidate words overlap they are incompatible. Otherwise the
candidate events alone give probability at most $(2H\lambda/D)^p$.
Coincident starts of different types are impossible. The factorial
moments on disjoint location-type cells therefore have the Poisson
limits, which determine the laws. The same bound gives tight counts
on compact intervals. Subdivision into a fine mesh, with probability
of multiple points per cell tending to zero in the mesh limit by the
second factorial moment, also gives convergence of the ordered types.

On a $D$-bit word use only decisions entirely inside that word, applying
the finite-layer rule to its ordered points. The neglected end strip
has hit probability $O_H(\log D/D)$. At any fixed finite collection
of rescaled locations (also along converging locations) the simulated
grid outputs have the joint limit just described, because Poisson
points avoid fixed endpoints. Use the first coordinate on an input
word and the second coordinate on the next word. The one-bit offset
vanishes under rescaling. Thus the normalized lag sums for these
provisional categorical tests converge to the finite-layer integrated
covariances by bounded convergence of step functions.

Finally make each categorical coordinate a true order on all $2^D$
words. Its marginal differs in total variation from the uniform grid
law by at most $\epsilon_H+o(1)$. Move surplus words to deficit cells
and order arbitrarily within cells. The desired counts are integers
once $D$ exceeds the grid depth. By uniform word marginals and a
union bound this changes every normalized covariance on the grid by
$O(\epsilon_H)+o(1)$, uniformly over lags before averaging. Removing
the layer cutoff has the same error. Increasing $H$ and the grid
depth by a diagonal choice gives approximation at all large dimensions.
A second diagonal choice covers every member of the closure.

The space of attainable limits is compact by the countable bounded
coordinates and the proved characterization. The continuity already
proved gives \eqref{constant}. For the upper limit take maximizing
orders at each dimension and extract a convergent subsequence along
the limsup. For the lower limit use a full sequence realizing a
maximizing kernel. Corollary~\ref{tests} gives positivity, and the grid
bounds give finiteness. This completes Theorem~\ref{main}.
\end{proof}

\paragraph{Acknowledgment of AI assistance.}
Christopher D. Long directed the project. OpenAI ChatGPT developed
the proofs, generated the manuscript and verification programs, and
assisted with proof review and the literature search. The proofs
do not depend on the computational checks.


\begin{thebibliography}{99}
\small
\bibitem{ach} R. A. Arratia, E. R. Canfield and A. W. Hales,
Random feedback shift registers and the limit distribution for largest
cycle lengths, \emph{Combin. Probab. Comput.} \textbf{32} (2023),
no.~4, 559--593. \doi{10.1017/S0963548323000020}.

\bibitem{db} N. G. de Bruijn,
\href{https://research.tue.nl/p/en/research-outputs/a-combinatorial-problem}{A combinatorial problem},
\emph{Proc. Kon. Ned. Akad. Wetensch.} \textbf{49} (1946),
no.~7, 758--764.

\bibitem{flye} C. Flye Sainte-Marie, Solution \`a la question
n\textsuperscript{o}~48, \emph{L'Interm\'ediaire des Math\'ematiciens}
\textbf{1} (1894), 107--110.

\bibitem{gs} D. Gabric and J. Sawada,
Investigating the discrepancy property of de Bruijn sequences,
\emph{Discrete Math.} \textbf{345} (2022), no.~4, article 112780.
\doi{10.1016/j.disc.2021.112780}.

\bibitem{kal} O. Kallenberg,
\emph{Probabilistic Symmetries and Invariance Principles},
Springer, New York, 2005. \doi{10.1007/0-387-28861-9}.

\bibitem{kuiper} N. H. Kuiper, Tests concerning random points on
a circle, \emph{Proc. Kon. Ned. Akad. Wetensch. Ser. A}
\textbf{63} (1960), 38--47. \doi{10.1016/S1385-7258(60)50006-0}.

\bibitem{lp} Z. Lipt\'ak and L. Parmigiani,
A BWT-based algorithm for random de Bruijn sequence construction,
in J. A. Soto and A. Wiese (eds.), \emph{LATIN 2024: Theoretical
Informatics, Part I}, Lecture Notes in Computer Science \textbf{14578},
Springer, 2024, 130--145. \doi{10.1007/978-3-031-55598-5_9}.

\bibitem{long} C. D. Long, Cycle universality for a single Thorp shuffle,
\href{https://hexagonmath.org/2612.00084v2}{Hexagon preprint 2612.00084v2}
(2026).

\bibitem{pw} M. Perman and J. A. Wellner,
An excursion approach to maxima of the Brownian bridge,
\emph{Stochastic Process. Appl.} \textbf{124} (2014), no.~9,
3106--3120. \doi{10.1016/j.spa.2014.04.008}.

\bibitem{sg} J. Sawada and D. Gabri\'c,
Las Vegas algorithms to generate universal cycles and de Bruijn
sequences uniformly at random, \emph{RAIRO Theor. Inform. Appl.}
\textbf{59} (2025), article 21. \doi{10.1051/ita/2025019}.

\bibitem{thorp} E. O. Thorp,
Nonrandom shuffling with applications to the game of Faro,
\emph{J. Amer. Statist. Assoc.} \textbf{68} (1973), no.~344,
842--847. \doi{10.1080/01621459.1973.10481434}.
\end{thebibliography}
\end{document}